\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,textwidth=149mm,textheight=231mm,centering]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Suhan Li},pdftitle={Generic Vopěnka and a non-Mahlo class of ordinals}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\crit}{\operatorname{crit}}

\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\Con}{\operatorname{Con}}

\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\GBC}{\mathsf{GBC}}
\newcommand{\gVP}{\mathsf{gVP}}

\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Generic Vop\v enka and non-Mahlo ordinals]{Generic Vop\v enka and a non-Mahlo class of ordinals}
\author{Suhan Li}
\thanks{ORCID \href{https://orcid.org/0009-0007-0341-1744}{0009-0007-0341-1744}. 
Preprint distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\date{29 December 2026}
\begin{document}
\begin{abstract}
Over $\GBC$ we prove that the full generic Vop\v enka principle together
with a class club avoiding the regular cardinals implies a proper class
of $\omega$-Erd\H os cardinals in the set universe. We code a club and a
global well-order into one class parameter. The club gives a fixed ordinal
above a virtual critical point, and the order supplies a fixed
counterexample if the partition relation fails. Together with Wilson's
upper bound, this determines the consistency strength of the theory in
Question~6.2 of Dimopoulos, Gitman and Nielsen.
\end{abstract}
\maketitle

\section{Full and finite-language principles}

Dimopoulos, Gitman and Nielsen \cite[Corollary 5.13]{DGN} show that the
virtual Vop\v enka principle for finite languages together with the
failure of Mahloness of the ordinals is equiconsistent with a virtually
Berkeley cardinal. They ask in Question~6.2 whether the same starting
hypothesis suffices for the full principle.

Work in G\"odel--Bernays set theory with global choice, denoted by
$\GBC$. The full generic Vop\v enka principle $\gVP$ says that for every
proper class of structures in a common set-sized language there are two
distinct members such that an elementary embedding from one to the other
exists in a set-forcing extension. Failure of Mahloness of $\Ord$ means
that some closed unbounded class of ordinals contains no regular cardinal.
The witnessing class need not be definable from set parameters.

For an ordinal $b$ and a cardinal $\xi$, write
$b\to(\omega)^{<\omega}_{\xi}$ if every coloring
$F:[b]^{<\omega}\to\xi$ admits a set $I$ of order type $\omega$
such that $F$ is constant on $[I]^n$ for each $n<\omega$. Constants
for different $n$ may differ. We use the regressive definition
of $\omega$-Erd\H os from \cite[\S1]{Wilson}. On each club in the
cardinal, every regressive coloring of nonempty finite subsets
has such a homogeneous set in the club. Regressivity requires
$F(s)<\min s$ when $\min s>0$.

\begin{theorem}\label{main}
Suppose $\gVP$ holds and $\Ord$ is not Mahlo. For arbitrarily large
cardinals $\kappa$ there is an ordinal $b>\kappa$ such that
\[
                       b\longrightarrow(\omega)^{<\omega}_{\kappa}.
\]
Consequently the set universe contains a proper class of $\omega$-Erd\H os
cardinals.
\end{theorem}

Wilson's equiconsistency theorem \cite[Theorem 3.5]{Wilson} uses the
failure of $\Delta_2$-Mahloness. Its upper bound also applies here.
For the converse we must allow an arbitrary class club. Wilson's
fixed-ordinal argument over $L$ in \cite[Lemma 2.8]{Wilson} suggests
the partition argument. To obtain the partition relation in $V$,
we arrange that the virtual embedding can recognize a particular bad
coloring of the ground universe.

\section{Coding two predicates}

Let $C$ be a club class avoiding regular cardinals. Choose a class
well-order $\triangleleft$ whose restriction to each set is a well-order.
For example, use global choice to well-order each rank layer and compare
ranks first. By elementary class comprehension form the unary class
\[
 A=\{\seq{0,\xi}:\xi\in C\}
   \ \cup\
   \{\seq{1,\seq{x,y}}:x\triangleleft y\}.
\]
Both predicates can be recovered using bounded finite coding overhead.

We use Gitman and Hamkins \cite[Definition 6 and Theorem 7]{GH}.
For this $A$ there are unboundedly many cardinals $\kappa$ such that
for every $\lambda>\kappa$ there exist an ordinal $\tau$ and, in a
set-forcing extension, an elementary embedding
\begin{equation}\label{virtual}
 j:(V_\lambda,\in,A\cap V_\lambda)
       \longrightarrow (V_\tau,\in,A\cap V_\tau),
       \qquad \crit(j)=\kappa .
\end{equation}
The two structures in \eqref{virtual} are ground structures. No lower
bound on $j(\kappa)$ beyond $\kappa$ is included here. Fix one such
uncountable $\kappa$.

\begin{lemma}\label{club}
There is a ground ordinal $b>\kappa$ fixed by every witness
\eqref{virtual} at a limit height $\lambda>b+\omega$.
\end{lemma}
\begin{proof}
First $\kappa$ is regular in the ground. Otherwise choose a ground
cofinal $g:\delta\to\kappa$ with $\delta<\kappa$, and take the source
high enough to contain $g$. Since $j$ fixes $\delta$ and all the values
of $g$, we have $j(g)=g$. Elementarity makes this same function cofinal
in $j(\kappa)>\kappa$, a contradiction.

Thus $\kappa\notin C$, so $d=\sup(C\cap\kappa)<\kappa$ by closedness.
Let $b$ be the least member of $C$ strictly above $d$. This definition
also works when $C\cap\kappa$ is empty. Then $b>\kappa$. For a witness
at the indicated height, monotonicity on ordinals gives $\tau\geq\lambda$.
Both expanded ranks compute the first $C$-point above $d$ correctly,
since the required codes through $b$ are present. As $j(d)=d$,
elementarity gives $j(b)=b$.
\end{proof}

Choose such a $\lambda$ and a virtual embedding $j$. Work in the
extension containing it, retaining ground interpretations of the sets
in the two ranks.

\begin{lemma}\label{bad}
If $b\to(\omega)^{<\omega}_{\kappa}$ fails in the ground, there are
$\alpha<\kappa$ and a ground coloring $F:[b]^{<\omega}\to\alpha$
with $j(F)=F$ and no homogeneous sequence in the ground.
\end{lemma}
\begin{proof}
For every $\beta\leq b$, the ground colorings into $\beta$, candidate
increasing $\omega$-sequences in $b$ and all the relevant finite
comparisons are available in both ground ranks, since their ranks are
below $b+\omega$. Consequently the two structures compute the ground
partition tests correctly. As $\kappa<j(\kappa)<b$, the target satisfies
\[
        \exists\beta<j(\kappa)\quad
                     b\nrightarrow(\omega)^{<\omega}_{\beta}
\]
with witness $\kappa$. Reflecting this assertion gives a ground failure
at some $\alpha<\kappa$.

Take the $\triangleleft$-least counterexample $F$ for $b,\alpha$ in
the ground. Both ranks see the same candidate set and the same order on
it. The codes for comparisons of colorings have rank below $b+\omega$.
The parameters $b,\alpha$ are fixed, so elementarity gives $j(F)=F$.
\end{proof}

\section{Arbitrary gaps in the critical sequence}

Put $\kappa_0=\kappa$, $\kappa_{i+1}=j(\kappa_i)$ and
$I=\{\kappa_i:i<\omega\}$. Since $j$ is increasing and fixes $b$,
the sequence is strictly increasing and stays below $b$. Each finite
subset of $I$ is a ground set of ordinals. We do not assume that $I$
belongs to the ground.

\begin{lemma}\label{rows}
For every $\alpha<\kappa$ and every ground $F:[b]^{<\omega}\to\alpha$
fixed by $j$, the set $I$ is homogeneous for $F$.
\end{lemma}
\begin{proof}
Induct on $n$ simultaneously for all such colorings. The case $n=0$
is immediate. Suppose the assertion holds for $n$. For each
$\xi<\kappa$ the ground coloring
\[
                    F^\xi(u)=F(\{\xi\}\cup u)
\]
is fixed. Indeed its definition uses only fixed parameters and is
absolute between the two ranks. For $t,u\in[I]^n$ the induction
hypothesis therefore yields
\[
           F(\{\xi\}\cup t)=F(\{\xi\}\cup u)
                     \qquad(\xi<\kappa).
\]
Let $g_t$ and $g_u$ be the two functions on $\kappa$ displayed here.
Both are ground functions in $V_\lambda$, and they are equal.
Apply $j$ to the equality and evaluate the two image functions at the
new argument $\kappa<j(\kappa)$. As finite images are pointwise,
\begin{equation}\label{evaluation}
 F(\{\kappa\}\cup j[t])
   =j(g_t)(\kappa)=j(g_u)(\kappa)
   =F(\{\kappa\}\cup j[u]).
\end{equation}
Thus all $(n+1)$-subsets with least element $\kappa$ have the same color.

For indices $i_0<\cdots<i_n$, subtract $i_0$ from every index.
The resulting tuple starts at $\kappa$. Applying $j$ successively
$i_0$ times to this finite set gives the original tuple as a set.
At every step the arguments remain below $b$ and their color is
below $\kappa$, hence fixed. Together with \eqref{evaluation} this
proves the induction step, regardless of the intervening gaps.
\end{proof}

For pairs, invariance under a common shift alone would allow a color to
depend on the difference of the two indices. Equation~\eqref{evaluation}
eliminates that dependence by comparing all rows at once.

\begin{proof}[Proof of Theorem~\ref{main}]
Assume a failure and let $F$ be given by Lemma~\ref{bad}. In the ground
form the tree of finite increasing sequences from $b$ whose ranges
are homogeneous for $F$ at each finite size. A branch is precisely an
increasing homogeneous $\omega$-sequence, since every finite comparison
occurs in a sufficiently long initial segment. If there is no such branch
in the ground, the ground axiom of choice gives an ordinal rank decreasing
on proper extensions in the tree. This function remains a rank after
forcing. Lemma~\ref{rows} gives a branch there, contradicting the rank.
This is the well-founded-tree argument used in Silver's method
\cite{Silver,Wilson}.

Thus the ground satisfies the asserted relation for $b$. Passing to a
cardinal $\eta\geq b$ preserves the relation by restriction of colorings.
By the partition characterization recorded in \cite[\S1, before
Theorem 1.4]{Wilson}, for any cardinal $\xi\geq2$ the least cardinal
satisfying the relation with $\xi$ colors, if it exists, is
$\omega$-Erd\H os and exceeds $\xi$. Apply this to arbitrarily large
$\kappa$.
\end{proof}

\section{The consistency comparison}

\begin{corollary}
The following theories are equiconsistent.
\begin{align*}
 T_{\rm full}&=\GBC+\gVP+\text{$\Ord$ is not Mahlo},\\
 T_{\rm class}&=\ZFC+\text{there is a proper class of
                           $\omega$-Erd\H os cardinals}.
\end{align*}
\end{corollary}
\begin{proof}
Theorem~\ref{main} proves the lower bound in the set part of any model
of $T_{\rm full}$. Conversely Wilson \cite[Theorem 3.5]{Wilson} obtains
from $\Con(T_{\rm class})$ the consistency of $\GBC+\gVP$ with a
$\Delta_2$-definable club avoiding the regular cardinals. This club
witnesses the required failure of Mahloness.
\end{proof}

Let $T_1$ be $\ZFC$ with a virtually Berkeley cardinal. By Wilson's
result as stated in \cite[Theorem 5.2]{DGN}, the least virtually
Berkeley cardinal is the least $\omega$-Erd\H os cardinal when either
exists. The theory $T_{\rm class}$ proves $\Con(T_1)$ by taking the
rank below the second $\omega$-Erd\H os cardinal. The latter is
inaccessible, and the partition property of the first is absolute
to this rank by the bounds on the sets involved.

In particular $T_{\rm full}$ proves $\Con(T_1)$. If $T_{\rm full}$ is
consistent, $\ZFC$ cannot prove
$\Con(T_1)\Rightarrow\Con(T_{\rm full})$, since then $T_{\rm full}$
would prove its own consistency, contrary to the second incompleteness
theorem. This answers Question~6.2 in the sense of provable relative
consistency reductions. It makes no claim that a material implication
between two true arithmetic consistency sentences is false.

\section*{Scope of the Lean verification}
The supplement \texttt{CriticalRows.lean} checks the fixed club point
calculation, the arbitrary-gap induction, the construction of a branch
and the partition conclusion under explicit transfer assumptions.
The action on ground colorings and evaluation of image rows are parameters.
The production of virtual embeddings, the interpretation of the class
predicates, the ground well-foundedness certificate and the cited
consistency results are supplied outside Lean.

\medskip
\begingroup\footnotesize
\noindent\textit{Provenance and AI disclosure.}
This manuscript develops a \href{https://github.com/Infinilux/xiaoti-kuangzuo/blob/1dde37b7e67dc811e36012c93eb9699c6ce87049/problems/gitman-nielsen-full-gvp-nonmahlo-q62/PaperProof.md}{research note in the Infinilux repository}.
The mathematical arguments, exposition and Lean supplement were generated
primarily by AI using OpenAI Codex. No part of the argument has been
independently checked and understood by a human reviewer. The automated
checks cover only the results specified above.
\par\endgroup
\end{document}